\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs}
\usepackage[a4paper,margin=29mm,top=25mm,bottom=27mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{13506A}
\usepackage[unicode,colorlinks,allcolors=ink,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={Xuyang Peng},
  pdftitle={First-Visit Trees for Contextual Equivalence in the Lambda Calculus},
  pdfkeywords={lambda calculus, contextual equivalence, root activity, normal forms, TLCA, Lean 4}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\newcommand{\W}{\mathsf W}
\newcommand{\T}{\mathsf T}
\newcommand{\SA}{\mathsf{SA}}
\newcommand{\HA}{\mathsf{HA}}
\newcommand{\AX}{\SA_X}
\newcommand{\NF}{\mathsf{NF}}
\newcommand{\tree}{\mathcal D}
\newcommand{\red}{\twoheadrightarrow_\beta}
\newcommand{\wh}{\mathrel{\longrightarrow_{\!w}}}
\newcommand{\whs}{\mathrel{\longrightarrow_{\!w}^{*}}}
\newcommand{\floorof}[2]{#1\mathrel{\Downarrow_{\!f}}#2}
\newcommand{\ask}{\mathsf{ask}}
\newcommand{\use}{\mathsf{use}}
\newcommand{\bind}{\mathsf{bind}}
\newcommand{\ap}{\mathsf{app}}
\newcommand{\idx}{\mathsf{var}}
\newcommand{\hole}{\square}
\newcommand{\I}{\mathsf I}
\newcommand{\og}{\mathsf O}
\newcommand{\Lam}[2]{\lambda^{#1}.\,#2}
\newcommand{\Pow}{\mathcal A}
\newcommand{\arglist}{\vec A}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}

\title{First-Visit Trees for Contextual Equivalence\\in the Lambda Calculus}
\author{Xuyang Peng}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We give tree representations for the five contextual equivalences in
TLCA Problem~18 on finite untyped $\lambda$-terms. The trees record
where a head computation first needs another instruction from its
environment. Two fixed closed terms locate that instruction. For
strong activity relative to a set $X$, a computation may also leave
arguments permanently on its stack. We isolate the remaining dependence
on $X$ in a finite conjunction of reachability tests. Three tests
recognize a visit of any prescribed arity for arbitrary $X$.
For normal-form parameters the current subtree suffices. In general,
two identical subtrees can differ in whether a visit occurs. We also treat infinite targets by coinductive
reduction from finite sources.
A single permanent argument gives access to exact normal forms.
We characterize the resulting contextual preorders for all normal
forms and for the identity by simultaneous substitutions and finite
argument lists. The tree representations, the arity theorem and the
preorder characterizations are formalized in Lean~4.
\end{abstract}

\section{Introduction}

What can a context learn from a diverging term? Fix
$\I=\lambda x.x$ and compare the two terms
\[
  \Omega=(\lambda x.xx)(\lambda x.xx)
  \qquad\text{and}\qquad \Omega A .
\]
Neither $\Omega$ nor $\Omega A$ reaches a weak head normal form.
At the top of $\Omega A$, however, the application is permanent.
The function can never become an abstraction. This distinguishes the
two terms by top normalization. There is a further distinction if we
ask whether the arguments left on the spine can be reduced to members
of a specified set $X$. In this example the question concerns $A$
alone. The head computation never runs $A$.

Dezani-Ciancaglini, Severi and de Vries asked for trees characterizing
five ways to observe a term in all contexts~\cite{TLCA}. The first two
observations are weak head and top normalization. The other three
concern forms of activity, distinguished by what may surround a
root-active term. Write $P(U)$ for success of an observation, including
the reductions allowed in making it, and put
\[
 M\sim_P N \quad\Longleftrightarrow\quad
 \forall C[\hole]\quad P(C[M])\ \longleftrightarrow\ P(C[N]).
\]
Contexts have one hole and may bind free variables of the inserted term.

\begin{thm}[First-visit trees]\label{th:main}
For each of $\W,\T,\SA,\AX,\HA$ in Section~\ref{sec:forms}, the
construction in Section~\ref{sec:construction} assigns to every finite
term $M$ a countably branching labelled tree $\tree_P(M)$ satisfying
\[
             M\sim_P N\quad\Longleftrightarrow\quad
             \tree_P(M)=\tree_P(N).
\]
Here $X$ is any set of finite terms. Section~\ref{sec:infty} also
allows infinite targets. A node is a Boolean leaf or asks
for one instruction at a numbered position. Equality is literal
equality of labels and domains at finite addresses.
\end{thm}

The context supplies its syntax one constructor at a time. A copied
argument retains its original position, even when two copies are run
in different environments. A question therefore asks for a piece of
syntax only on its first visit. Its answer is shared. For four
observations, when there is no next visit, a single bit completes the
tree at that address. The example $\Omega A$ explains the extra rule
for the fifth. After the last visit, information about $A$ can still
matter. We give a common labelling rule for both sources of information
and prove that an actual visit always takes precedence.

Two features of the construction will be important. First, the next
visit can be located by changing one instruction subtree at a time
between two fixed closed programs. This gives the same procedure for
weak head normalization, top normalization and both forms of strong
activity. Head activity uses the same programs under leading binders.
Second, for relative strong activity the whole tree determines
both the position and the number of arguments at a visit. One
of three tests may need to start again at the root. For a set of
normal forms, even the subtree at the current stage determines
these data. This distinction is sharp
(Section~\ref{sec:arity}). The trees may be noncomputable, as
their definition uses negative information about head computations.

The frame $\Omega\hole$ connects the parameterized question to two
observational preorders from Manzonetto~\cite[\S6.5]{Man}. One asks for
preservation of every particular normal form, the other for preservation
of $\I$. Section~\ref{sec:targets} gives a context lemma for both.
It also identifies an extra test needed when the only requested answer
is $\I$. The proof tracks the use of an argument through a successful
normalization, including uses inside copies of other arguments.

The Lean~4 proofs are at
{\small\url{https://github.com/Galuisss/first-visit-trees-lean}}.

\paragraph{Related work.}
Abramsky~\cite[Definitions~2.3--2.4 and Proposition~2.5]{Abr}
characterizes lazy observation by applicative tests, starting with
closed terms and extending to open terms by closing substitutions. Dezani-Ciancaglini and Giovannetti~\cite[\S3]{DG}
explain why equality of L\'evy--Longo trees and equality of Berarducci
trees can respectively distinguish more than weak head and top
observation in the pure calculus. Our trees branch on answers to
requests for syntax. A term determines which part of that syntax to
request next. The definitions of top normal form and activity come
from Berarducci~\cite{Ber}, Severi and de Vries~\cite[Definitions~5--7]{SV}
and Kennaway et al.~\cite[Definitions~33, 36, 39, 46 and Lemma~38]{KSSV}.
Source terms and contexts are finite throughout.

\section{The permanent arguments of a term}\label{sec:forms}

Write $\red$ for zero or more $\beta$-contractions anywhere, modulo
renaming of bound variables. A neutral term is a variable with a
possibly empty list of arguments. A weak head normal form is a neutral
term or an abstraction. A top normal form is a variable, an abstraction,
or an application $UV$ such that $U$ cannot reduce to an abstraction.
We call $R$ \emph{root-active} if for every $R\red U$ there is a
reduction $U\red(\lambda x.B)A$. Equivalently, $R$ has no top normal
form. Indeed, top normal forms are preserved by reduction and exclude
root redexes. A reduct which is not a top normal form is an application
whose left part can reduce to an abstraction.

Each row below means that some reduct has the indicated form. The
integers $b,k$ can be zero and $R$ is root-active.
\[
\begin{array}{c@{\qquad}l}
\W & \text{weak head normal form}\\
\T & \text{top normal form}\\
\SA & R A_1\cdots A_k\\
\AX & R A_1\cdots A_k\quad(A_i\in X)\\
\HA & \lambda x_1\ldots x_b.R A_1\cdots A_k
\end{array}
\]
An additional existential finite reduction in front of any row gives
the same predicate. Confluence and preservation of the indicated
forms imply $\beta$-invariance of $\W,\T,\SA,\HA$. For the active
forms, the essential point is that $R$ stays root-active and no
application on the displayed spine can contract. For $\AX$ we shall
need invariance under a more specific kind of step.

\subsection{Weak head reduction}

Write $\wh$ for contraction of the head redex
$(\lambda x.B)A\vec V\wh B[A/x]\vec V$, and $\whs$ for its reflexive
transitive closure. We use the following form of head factorization
\cite[Lemma~11.4.6]{Bar}, also proved in~\cite{AFG}. If $M\red N$ then
\[
                         M\whs U\ H_{\mathrm{int}}\ N ,
\]
where $H_{\mathrm{int}}$ relates a variable to itself, relates
$\lambda x.B$ to $\lambda x.B'$ when $B\red B'$, and relates $UV$
to $U'V'$ when $U\,H_{\mathrm{int}}\,U'$ and $V\red V'$. In particular
it preserves every application on the left spine. In the usual head
factorization one stops the head segment at the first outer abstraction
and puts further work under that binder into the internal part.

For clarity, the formal proof also derives this factorization directly.
In one parallel reduction give each free variable a natural weight.
An uncontracted abstraction charges one plus the cost of its body with
bound weight zero. An uncontracted application charges one plus the sum
of the two costs. A contracted redex charges one plus the body cost
with the argument cost as bound weight. Substitution at the assigned
weight preserves the cost, by induction on the parallel step.
Consequently a contraction of the head redex in the parallel step
can be performed first, leaving a parallel step of strictly smaller
cost. For an uncontracted application, factor the parallel step
on its left and keep the right step in the internal part. Induction gives
a weak head segment followed by an internal parallel step. To compose
these factorizations, pull a weak head step back across an internal
parallel step. The same redex is present on the left and the two
contracta are related by parallel substitution. Iteration gives the
stated factorization. We use Church--Rosser in its common-reduct form.
In the formalization the diamond for parallel reduction follows by
reducing both outcomes to the complete development.

\subsection{A finite description of a divergent computation}

Use the following rules to define the list of permanent arguments,
in order from the outside in. We call it the \emph{floor} of the term.
\[
 \frac{R\text{ root-active}}{\floorof R{[]}}
 \qquad
 \frac{M\whs U V\qquad\floorof U L}
      {\floorof M{V::L}} .
 \tag{1}\label{eq:floor}
\]
The list records the actual arguments exposed by weak head reduction.
In particular a redex inside $V$ survives in the record.

\begin{lem}\label{lem:floor}
If $\floorof M L$, then $M$ cannot reduce to an abstraction. If
$M\whs N$, then $\floorof M L$ iff $\floorof N L$. A term has at most
one floor.
\end{lem}
\begin{proof}
For the first assertion use induction on (1). In the second rule
$U$ cannot become an abstraction, so every reduct of $UV$ is an
application. Confluence gives the assertion for $M$.

A preceding head segment can be added to the second rule, and root
activity is invariant under conversion. To remove a first head step,
use determinism if the segment in the second rule is nonempty.
Otherwise $M=UV$ and the step is in $U$ by the first assertion.
Use induction on the shorter floor of $U$.

The empty list and a nonempty list would give both root activity and
a top normal form. For two nonempty lists, the two witnessing head
segments are comparable by determinism. After reaching $UV$ in the
shorter segment the remaining steps are confined to $U$. Thus the
outer arguments agree literally. Remove the extra steps on the left
and use induction for the remaining lists.
\end{proof}

\begin{prop}[Permanent argument criterion]\label{prop:floor}
For arbitrary $X$, put $B_X=\{A:\exists V\in X,\ A\red V\}$. Then
\[
 \AX(M)\quad\Longleftrightarrow\quad
 \exists L\ \bigl(\floorof M L\ \land\ \forall A\in L,\ A\in B_X\bigr).
 \tag{2}\label{eq:test}
\]
In particular, $\SA$ means existence of a floor, and $\AX$ is invariant
under weak head steps.
\end{prop}
\begin{proof}
Factor a reduction to $R A_1\cdots A_k$. If $k=0$, the starting
term is root-active. Otherwise the internal part preserves the outer
application. We obtain $M\whs UV$, $V\red A_k$ and
$U\red R A_1\cdots A_{k-1}$. Apply induction to $U$.
Conversely, follow the segments in (1), lifting inner segments through
outer applications. Reduce each retained argument to its chosen member
of $X$. The last assertion follows from Lemma~\ref{lem:floor}.
\end{proof}

For $\HA$ one may open leading abstractions. Indeed
$\HA(\lambda x.U)$ iff $\HA(U)$ with $x$ regarded as a fresh variable,
and on terms which cannot become abstractions $\HA$ agrees with $\SA$.
A finite successful witness specifies just how many binders to open.

\begin{cor}\label{cor:frame}
For every $X$ one has
\[
                        \AX(\Omega A)\quad\Longleftrightarrow\quad A\in B_X.
 \tag{3}\label{eq:frame}
\]
The predicate $\AX$ is invariant under $\beta$-conversion exactly when
$B_X$ is closed under reduction.
\end{cor}
\begin{proof}
The floor of $\Omega A$ is $[A]$. This proves (3) and necessity.
For sufficiency, one may replace $X$ by $B_X$ in (2) since
$B_{B_X}=B_X$. The resulting active forms are preserved by reduction.
Apply confluence.
\end{proof}

In particular every set of normal forms satisfies the criterion by
confluence. For $X=\{\I\I\}$ the frame accepts $\I\I$ and rejects
its contractum $\I$. This is why the instructions in the next
section insert terms literally.

\subsection{Strong convergence in the parameterized observation}\label{sec:infty}

Severi and de Vries~\cite[Definition~7(3)]{SV} allow a strongly
convergent reduction to the relative active form. The target set
$Y$ may contain infinite terms. We reduce this convention to the
finite one by changing the parameter. Write $U\to^\infty V$ for
coinductive $\beta$-reduction. For finite sources it is the greatest
relation satisfying the following rules. Read abstraction bodies in
the extended de Bruijn scope, choosing the binder fresh for $U$ in
named notation.
\[
\begin{aligned}
 U\to^\infty x &\iff U\red x,\\
 U\to^\infty \lambda x.V &\iff
   \exists B\ (U\red \lambda x.B\ \land\ B\to^\infty V),\\
 U\to^\infty V W &\iff
   \exists A,B\ (U\red A B\ \land\ A\to^\infty V\ \land\ B\to^\infty W).
\end{aligned}
\]
Every source in these premises is finite. This presentation agrees
with existence of a strongly convergent reduction
\cite[Definition~4.2 and Corollary~6.6]{Cza}. For a finite target
it agrees with finite reduction, by induction on the target.

For $R$ reachable from a finite term, $R$ is root-active iff every
finite $U$ with $U\to^\infty R$ is root-active. Indeed, root normal
forms on finite terms are exactly top normal forms and can be reached
by finite weak head reduction whenever they exist
\cite[Definition~4.3 and Lemma~5.22]{Cza}. Root activity is closed under
infinitary reduction and expansion \cite[Theorem~5.46]{Cza}.

\begin{prop}\label{prop:infty}
Put $X_Y=\{U\text{ finite}:\exists V\in Y,\ U\to^\infty V\}$.
A finite term passes the strongly convergent relative activity test
with parameter $Y$ iff it passes $\SA_{X_Y}$. In particular the tree
for the former test is $\tree_{\SA_{X_Y}}$. For $Y$ consisting of
finite terms the original $\tree_{\SA_Y}$ suffices.
\end{prop}
\begin{proof}
Unfold a reduction to $R V_1\cdots V_k$ at the $k$ displayed
applications. Lifting the finite segments on the left through outer
applications gives a finite reduction to $U A_1\cdots A_k$, with
$U\to^\infty R$ and $A_i\to^\infty V_i$. Thus $U$ is root-active
and each $A_i$ belongs to $X_Y$. Conversely, from such a finite
reduct use the application rule repeatedly with the witnessing
reductions on the right and the reflexive reduction of $U$ on the
left. A preceding finite segment is absorbed by the first unfolding.
For finite targets $X_Y=B_Y$, so (2) and $B_{B_Y}=B_Y$ finish the
proof.
\end{proof}

\section{Asking for one instruction}\label{sec:visits}

A program is a finite expression
\[
           E ::= \use\mid \idx(j)\mid \bind(x,E)\mid \ap(E,E').
\]
It is a context with any finite number of occurrences of $\use$, which
stands for the term being tested. A program can also be supplied in
pieces. At any stage its missing subexpressions occupy distinct slots.
Filling one slot supplies one constructor, with fresh slots for its
children. When the evaluator copies a missing subexpression, both
copies still refer to the same slot.

\paragraph{Binding convention.}
Use natural numbers for free names and indices starting at zero for
de Bruijn syntax. The instruction $\idx(j)$ writes index $j$, including
indices referring outside the current binders. Keep a map $\sigma$
from the free names of the source term to their current indices.
It starts as the identity. Under $\bind(x,-)$ write an abstraction
and change the map to
\[
          x\longmapsto 0,\qquad y\longmapsto 1+\sigma(y)\quad(y\ne x).
\]
The instruction $\use$ writes the source with its free indices renamed
by the current map. Application is literal. Denote this reading by
$E[M]$. Binder annotations specify capture even at a slot which has
yet to be filled. Every ordinary one-hole context has such a coding,
by recording the names of the binders over its hole and writing the
other subterms with indices. Throughout, contraction uses
capture-avoiding substitution.

There is a small asymmetry here. In a program, a binder can capture
$x$ at $\use$ while an index in a fixed sibling refers to the free
name $x$ outside the binder. An ordinary named context uses the same
name convention on both sides. We give the translation explicitly,
since arbitrary $\AX$ only permits us to rely on weak head invariance.

\begin{lem}[Realizing capture]\label{lem:capture}
Let $E$ be a program with one $\use$ and fix a finite set of possible
free names for the source. There is an ordinary named one-hole context
$C$ such that $C[U]\whs E[U]$ for every source $U$ with these free
names.
\end{lem}
\begin{proof}
Enlarge the set of source names to $0,\ldots,n-1$. In the fixed
subterms of $E$, indices can refer to local binders, to binders on
the path to $\use$, or to outside names. Choose $d$ large enough
that every outside name in these subterms is less than $d$.
Represent outside name $j$ in a fixed subterm by the temporary name
$n+j$.

On the path to $\use$, keep the innermost binder for each captured
source name and give every other binder a distinct fresh name above
the temporary range. Translate indices in fixed subterms using these
binder names and the temporary names, choosing their local binders
fresh. Thus even a shadowed binder is available to fixed subterms.
At the hole, each source name is caught by its prescribed innermost
binder or is still free.

Around the resulting context abstract names $n+d-1,\ldots,0$,
outermost first. Apply these abstractions to the corresponding
variables, sending $x<n$ to $x$ and $n+j$ to $j$. The contractions
are all weak head steps. The simultaneous substitution they perform
restores every outside name in the fixed subterms, avoiding capture
by the inner binders, and leaves exactly the intended captures at
the hole. This gives $E[U]$ up to bound renaming.
\end{proof}

\begin{lem}\label{lem:many}
For every predicate $P$ invariant under weak head steps,
$M\sim_P N$ iff $P(E[M])$ and $P(E[N])$ agree for every complete
program $E$.
\end{lem}
\begin{proof}
Change one occurrence of $\use$ at a time. At each change, all other
occurrences are fixed terms in their current scopes. Apply
Lemma~\ref{lem:capture} to that one-hole program with a bound covering
both $M$ and $N$. Conversely every named context has a one-hole
coding. The same argument works for preservation in one direction.
\end{proof}

\subsection{Symbolic head computations}

A completion $i$ assigns a finite program to every slot number.
Only finitely many coordinates matter at a given stage. Reading a
partially filled program against $M$ gives a family of terms $F(i)$.
We need to describe such families also after contractions, when a slot
can have several pending substitutions.

Call $U$ a \emph{port at $q$} if for every closed term $D$,
\[
        i(q)=\ulcorner D\urcorner \quad\Longrightarrow\quad U(i)=D .
 \tag{4}\label{eq:port}
\]
Here $\ulcorner D\urcorner$ simply spells out its syntax using indices
and no $\use$. The equality is syntactic. The symbolic families are
generated by constant variables, pointwise abstraction and application,
and ports. In particular every constant term is a symbolic family.
An unfilled slot in any lexical environment satisfies (4).
Symbolic families are closed under simultaneous substitution of
symbolic families. For a port this follows from closedness of $D$.
For an abstraction one lifts the substitution by one index, using
closure under renaming proved the same way. These arguments apply
afresh at every stage of the program.

Write $F\whs G$ for pointwise weak head reduction. A \emph{visit} to
$q$ is generated by the following rules, with $G$ in the middle rule
an arbitrary family.
\[
  \frac{F\text{ is a port at }q}{F\triangleright q}
  \qquad
  \frac{F\triangleright q}{F\,G\triangleright q}
  \qquad
  \frac{F\whs G\quad G\triangleright q}{F\triangleright q}.
 \tag{5}\label{eq:visit}
\]
For a \emph{deep visit} $F\triangleright_d q$ also allow opening
an abstraction, so $F\whs\lambda x.G$ and $G\triangleright_d q$
suffice. In this definition the ordinary visits are the base cases.
Passing an argument on the stack does not visit it.

\begin{lem}[Exposure]\label{lem:expose}
If $F\triangleright q$, there is a fixed finite list of families
$U_1,\ldots,U_k$ such that whenever $i(q)=\ulcorner D\urcorner$
for a closed $D$,
\[
                     F(i)\whs D\,U_1(i)\cdots U_k(i).
 \tag{6}\label{eq:expose}
\]
\end{lem}
\begin{proof}
Use induction on (5). A port has the empty list. Application appends
one argument, since the same head steps lift through application.
The last rule prepends a head segment.
\end{proof}

We say the visit has \emph{arity} $k$ if (6) holds with a list of
length $k$. Theorem~\ref{th:three} will in particular show that this
number is unique for an ordinary visit.

\begin{lem}[Synchronization]\label{lem:sync}
Suppose a symbolic family $F$ has no visit. A finite segment
$F(i)\whs t$ at any one completion lifts to $F\whs G$ with $G$ symbolic,
$G(i)=t$ and $G$ having no visit. The outer constructors along the left
spine of $G(i)$ are shared by the whole family, down to a variable
or abstraction.
\end{lem}
\begin{proof}
A port at the root would be a visit. For an application the left
family again has no visit by (5). Thus one can inspect the whole
left spine using the constructors of the symbolic family. If a head
step is possible at $i$, the same redex is exposed in all completions.
Contract it pointwise. Closure under substitution gives another
symbolic family, and a visit there would give one at the start.
Now iterate.
\end{proof}

\begin{prop}[What remains after the last visit]\label{prop:passive}
If a symbolic family $F$ has no visit, the values of
$\W,\T,\SA$ on $F(i)$ are independent of $i$. Either no $F(i)$
has a floor, or there is a single list of symbolic families
$V_1,\ldots,V_s$ such that
\[
       \floorof{F(i)}{[V_1(i),\ldots,V_s(i)]}\qquad\text{for every }i.
\]
In the latter case, for every $X$,
\[
                 \AX(F(i))\ \longleftrightarrow\
                 \bigwedge_{a=1}^s V_a(i)\in B_X .
 \tag{7}\label{eq:residue}
\]
If $F$ has no deep visit, $\HA(F(i))$ is independent of $i$.
\end{prop}
\begin{proof}
A reduction to an abstraction or a neutral term factors through a
weak head segment exposing the same outer abstraction or variable
head. Lift this segment by Lemma~\ref{lem:sync}. This proves the
claim for $\W$ and also shows that the ability to become an abstraction
is uniform.

For $\T$ it remains to consider a reduction to $UV$ where $U$ cannot
become an abstraction. Factor it to expose $U'V'$ with $U'\red U$.
By confluence $U'$ cannot become an abstraction either. Lift the
head segment to all completions. The left family at this application
has no visit, so the preceding uniformity argument applies to it.
This proves the claim for $\T$, and hence for root activity.

Given one floor, induct on (1). The empty case uses uniform root
activity. In the other case lift the witnessing segment and split the
result into its left and right families. The induction hypothesis
applies on the left and the right family supplies one permanent
argument. This proves the assertion for $\SA$ and gives (7) by
Proposition~\ref{prop:floor}.

Finally factor a successful head-active reduction at its first
abstraction, if any. Lift the segment exposing that abstraction,
open the binder and continue with the body. A deep visit there would
have been one at the start. Induction on the number of leading binders
in the witness ends with the strong activity case.
\end{proof}

\subsection{Finding the visit with two closed programs}

Let $D=\lambda x y.xx$ and $\og=DD$. Then $\og\wh\lambda y.\og$,
so $\og$ consumes any finite stack and returns to itself. It has
a weak head normal form and has no head-active reduct. For the latter
claim, a strong active reduct is excluded by confluence with the
abstraction. If a head-active witness begins with a binder, factor
the reduction to that binder. The first step returns $\lambda y.\og$,
giving a witness with one fewer binder for $\og$. In contrast,
$\Omega\arglist$ is strongly active for every finite list $\arglist$
and has no weak head normal form.

Let $i_0$ fill every slot by $\Omega$ and let $i_q^+$ change just
slot $q$ to $\og$. We suppress quotation of closed programs.
\begin{thm}[Two probes]\label{th:probes}
For a symbolic family $F$ the following tests locate precisely its
visits.
\begin{align*}
 F\triangleright q
    &\quad\Longleftrightarrow\quad
       \W(F(i_0))\ne\W(F(i_q^+)),\\
 F\triangleright_d q
    &\quad\Longleftrightarrow\quad
       \HA(F(i_0))\ne\HA(F(i_q^+)).
\end{align*}
In each line at most one slot passes.
\end{thm}
\begin{proof}
If there is a visit to $r$, (6) shows that weak head success on
$i_q^+$ means exactly $q=r$, and on $i_0$ it always fails.
For a deep visit, open the finite prefix of abstractions. Head activity
on $i_q^+$ now means $q\ne r$, and on $i_0$ it always holds.
In the absence of the relevant visit use Proposition~\ref{prop:passive}.
\end{proof}

For a partially filled program, the visit of (5) is the first demand
for a missing instruction during head reduction. Run
to the first missing instruction, suspending substitutions at a slot.
Every earlier head step is common to all fillings. Reaching the slot
gives (5). If no such demand occurs, both probes follow the same
computation. In the weak case they either stop together or both run
forever. In the deep case, infinitely many openings preclude any
finite head-active witness. Otherwise consider the remaining weak
head run after the last opening.

On an infinite weak head run an outer application stays in place
exactly when there is no further root contraction. Its function then
cannot reach an abstraction, since factorization would expose the
abstraction in finitely many head steps. Conversely a reachable top
normal form on such a run gives a permanent application, by the
factorization argument in Proposition~\ref{prop:passive}. Thus root
activity on the run means infinitely many root contractions. If there
are only finitely many, strip the permanent outer application and
repeat on its function. This reads exactly the finite witnesses of
(1). The two runs agree on every stripping step since their contracted
positions agree up to the first demand. With no demand they agree on
existence of a floor, hence on head activity.

\section{The tree and its uniqueness}\label{sec:construction}

A visit inspects a slot by running it. A permanent argument in (7)
may inspect the same slot without running it. We first specify how
to choose a question in the latter case.

\paragraph{A rule for Boolean functions.}
Let $p$ be a predicate on completions depending on finitely many slots.
Call $q$ \emph{decisive} if there exist two finite programs $A,B$ such
that
\[
 \forall i\ (i(q)=A\Rightarrow p(i)),\qquad
 \forall i\ (i(q)=B\Rightarrow\neg p(i)).
 \tag{8}\label{eq:decisive}
\]
Two different slots cannot both be decisive, since we could put
the accepting program at one and the rejecting program at the other.
Call a slot \emph{essential} if changing just that slot can change
the result for some fixed filling of the others. Define $L(p)$ by
the following priorities.
\begin{enumerate}
\item If there is a decisive slot $q$, return $\ask(q)$.
\item Otherwise, if there is an essential slot, return $\ask(q)$
for the least such $q$.
\item Otherwise, return the common bit.
\end{enumerate}
For the last rule, any two completions can be compared by changing
the finitely many relevant coordinates one at a time. In particular,
$L$ only asks about essential slots. It depends on the function
extensionally.

\paragraph{The construction.}
Start with one unfilled slot numbered $0$ and next fresh number $n=1$.
Given the term $M$ and a partially filled program, let $F$ be its
reading as a family. Determine the node as follows.
\begin{enumerate}
\item For $\HA$ use the deep test of Theorem~\ref{th:probes}. For
all other observations use its weak test. If the test finds $q$,
write $\ask(q)$. Only numbers below $n$ need be tried.
\item If the test finds no slot, for $\W,\T,\SA,\HA$ return the bit
$P(F(i_0))$.
\item For $\AX$ with no visit, return zero if $F(i_0)$ has no floor.
Otherwise use $L$ on the conjunction in (7), with the permanent
arguments supplied by Proposition~\ref{prop:passive}. An empty
conjunction gives a leaf labelled one.
\end{enumerate}
At $\ask(q)$ take one child for each answer
$\use,\idx(j),\bind(x),\ap$. In slot $q$ write just this instruction.
For $\bind$ give its body slot $n$, and for $\ap$ give its left and
right children slots $n,n+1$. Continue with next fresh number $n+2$
in every case. Reserving both numbers even for a nullary answer makes
the numbering depend only on depth. A leaf has no children.

This defines $\tree_P(M)$ at all finite words of answers, with a
distinguished absent value below a leaf. In particular, no condition
at the end of an infinite path is required. Rule~3 may quantify over
arbitrary completions in testing (8). It does so only for the
reachability conditions on the retained arguments. For each of
the other four observations a node is determined by finitely many
evaluations of the indicated predicates.

\begin{ex}\label{ex:choice}
Let $M=\lambda x y.x$ and $N=\lambda x y.y$. Take two successive
application answers followed by $\use$ at the leftmost slot.
For either term the partial program is now
\[
                   ((\use\ \hole_4)\ \hole_2).
\]
Indeed the first application creates slots $1,2$, and the application
in slot $1$ creates $3,4$. The two terms ask for slots $4$ and $2$,
respectively. One can answer with $\I$ at $4$ and $\Omega$ at $2$.
Weak head and top observation then accept $M$ and reject $N$.
Strong and head activity give the opposite answers. The same holds
for relative strong activity for every $X$, since the accepting
floor is empty.

For source $\Omega$ the very same answers give
$\Omega\,\hole_4\,\hole_2$. There is no visit. With $X=\{\I\}$
both arguments must reduce to $\I$. Both slots are essential and
neither is decisive, so the next question is $\ask(2)$.
\end{ex}

\subsection{Why a first visit is observable}

Write $\Lam{k}{D}$ for $k$ vacuous abstractions over a closed term
$D$. At a visit with $k$ pending arguments, the programs in the table
give opposite results independently of every other filling.
\[
\begin{array}{c@{\qquad}cc}
   &\text{accept}&\text{reject}\\ \midrule
 \W,\T &\Lam{k}{\I}&\Lam{k}{\Omega}\\
 \SA,\AX,\HA &\Lam{k}{\Omega}&\Lam{k}{\I}
\end{array}
\]
Indeed the $k$ arguments are discarded by head steps in (6).
Use Proposition~\ref{prop:floor} for $\AX$ and open any initial
binders for a deep visit. In particular, finding $k$ is unnecessary
for the construction. Its existence proves decisiveness.

\begin{lem}\label{lem:local}
At every stage, put $p(i)=P(F(i))$. The label produced by the
construction equals $L(p)$.
\end{lem}
\begin{proof}
A visit forces priority (8) by the table. In its absence
Proposition~\ref{prop:passive} gives a constant function or precisely
(7). Uniqueness of the floor ensures that any choice of the witnessing
families gives the same function. Thus even when a visit on one side
is compared to a permanent argument test on the other side, equal
functions give equal labels.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Suppose first that $M\sim_P N$. By Lemma~\ref{lem:many} the initial
functions on completions are equal. Lemma~\ref{lem:local} gives equal
labels. On taking the same answer at a common question the two
functions are precomposed with the same map on completions, replacing
the queried slot by the new instruction with its children. They
remain equal. Induction on finite addresses proves equality of trees.

Conversely, follow a fixed complete finite program through two equal
trees. At any question read the outer constructor at that slot and
retain the appropriate immediate subprograms for the new slots.
An essential slot is still unfilled, since changing an unused
coordinate has no effect. The total number of constructors in the
subprograms at unfilled slots drops by exactly one. Hence we reach
a common leaf. Its bit is the value on the original program by
Lemma~\ref{lem:local}. Apply Lemma~\ref{lem:many} again.
\end{proof}

\begin{cor}\label{cor:beta}
For any $X$, the assignment $M\mapsto\tree_{\AX}(M)$ is
$\beta$-invariant iff $B_X$ is closed under reduction.
\end{cor}
\begin{proof}
Apply Corollary~\ref{cor:frame} inside each context in one direction,
and use the empty context in the other.
\end{proof}

\begin{ex}[An argument hidden from four observations]\label{ex:four}
Let $K=\lambda x y.x$. The Berarducci trees of $\Omega\I$ and
$\Omega K$ differ at the right child of the outer application, where
they display the distinct normal forms $\I$ and $K$~\cite[\S3]{DG}.
Yet the two terms have equal first-visit trees for each of
$\W,\T,\SA,\HA$. In fact, one may put any two closed terms in place
of $\I,K$.

To see this, treat the hole of a context as a slot. With no visit
(deep visit for $\HA$), use Proposition~\ref{prop:passive}. At a
visit, both closed fillings are exposed with some stack by (6),
after opening the leading binders in the deep case. For every closed
$A$ and every stack, $\Omega A\arglist$ fails $\W$ and passes
$\T,\SA,\HA$. Apply Theorem~\ref{th:main}. In contrast, the empty
context separates $\Omega\I$ and $\Omega K$ for $X=\{\I\}$ by (3).
\end{ex}

\section{Recovering the number of arguments}\label{sec:arity}

A label $\ask(q)$ in the relative activity tree can come from a
visit or from a permanent argument. We first distinguish the two
using the whole tree, then ask how much can be determined just from
the subtree rooted at the question. In a local test the current
depth $d$ is given, so the next fresh number is $1+2d$. We use
no labels above the current node.

\subsection{Three tests for arbitrary parameters}

Fix the partial program at the current address. Let $b$ fill all
slots by $\og$ and let $b_{q,m}$ replace just slot $q$ by
$\Lam{m}{\Omega}$. Write $F_m=F(b_{q,m})$, with $q$ understood.

\begin{thm}[Three tests]\label{th:three}
For every $X$, there is a visit to $q$ with exactly $k$ pending
arguments iff
\[
                \AX(F_k),\qquad \neg\AX(F_{k+1}),\qquad
                \AX(F_{k+1}\I).
\]
The tree determines all three answers for each proposed $q,k$.
\end{thm}
\begin{proof}
If the visit has arity $k$, the first two terms reduce by weak
head steps to $\Omega$ and $\lambda z.\Omega$, respectively.
The extra argument in the third test gives $\Omega$ again.

For the converse, observe that if $U$ has a floor then
$\AX(U\I)$ implies $\AX(U)$. Indeed the floor of $U\I$ adds
$\I$ to the floor of $U$, so (2) for the longer list implies
(2) for the shorter one. Thus the last two tests imply that
$F_{k+1}$ has no floor. By the first test $F_k$ has a floor.
Proposition~\ref{prop:passive} now forces a visit. It must be at
$q$, since $\og$ at any other visit would force failure in the
first test.

Let $\ell$ be the length of any witnessing list in (6).
If $\ell<k$, the first test leaves an abstraction. If $\ell>k$,
the second term reaches $\Omega$ with a possibly empty stack, hence
has a floor. Both are impossible, so $\ell=k$.

The address and the preceding question labels reconstruct the
partial program. The first two values can be read at the current
subtree by following the specified completions. For the third,
wrap the completed program for $F_{k+1}$ in one more application
with argument $\I$ and read this new finite program from the root.
\end{proof}

\subsection{What the current subtree determines}

Suppose $X\subseteq\NF$, where $\NF$ is the set of all $\beta$-normal
forms. A normal answer restricts which probes could have been run
in checking a permanent argument.

Call a closed program $D$ \emph{unsolvable} here if $D\arglist$
has no normal form for every finite list of arguments. We use only
$\og$ and $\Lam{m}{\Omega}$, for $m\geq 0$. The latter leaves either
more binders over $\Omega$ or $\Omega$ with arguments. For $\og$,
consume the stack. A normal form of $\og$ would have to be an
abstraction whose body was again a normal form of $\og$, by confluence
with $\lambda y.\og$. Descent in size excludes this possibility.

\begin{lem}[Preservation of a normal answer]\label{lem:dark}
Let $F$ be symbolic and let $i$ fill all slots by closed unsolvable
programs. If $F(i)\red t$ with $t$ normal, then $F(j)\red t$ for
every completion $j$.
\end{lem}
\begin{proof}
A visit would expose an unsolvable applied to a stack, by (6).
Confluence with $t$ rules this out. Induct on $t$. For a variable,
head factorization exposes that very variable, and synchronization
replays the segment at $j$. For an abstraction, expose the binder
and apply induction to the body family. For a normal application
$uv$, the internal part of the factorization reduces the left and
right parts separately to $u$ and $v$. Lift the segment exposing the
application, then apply induction to both families.
\end{proof}

Set $p(i)=\AX(F(i))$ and put
\[
                      S_q=\{m\geq 0:p(b_{q,m})=1\}.
\]

\begin{thm}[Local arity]\label{th:arity}
For a set $X$ of normal forms, there is a visit to $q$ with $k$
pending arguments iff
\[
                 p(b)=0,\qquad S_q\ne\varnothing,\qquad
                 \max S_q=k .
\]
Consequently the current subtree alone determines whether its
question is a visit and, if so, its arity.
\end{thm}
\begin{proof}
At a visit the default $\og$ gives failure. Exactly $k$ vacuous
binders expose $\Omega$ with empty floor. More than $k$ leave an
abstraction. If the visit is elsewhere, changing $q$ has no effect
on the failure forced by $\og$ there.

In the absence of a visit, a success on any $b_{q,m}$ gives a floor.
Apply Lemma~\ref{lem:dark} to each argument in (7), using the normal
form it reaches in $X$. This forces success on every completion,
including $b$. These cases prove the assertion. The subtree at the
given stage determines every value on a finite completion by the
decreasing-size argument of Theorem~\ref{th:main}.
\end{proof}

For example, in $\hole_q\,\I$ the arity is one. At $m=0$ we test
$\Omega\I$, so success means $\I\in B_X$. At $m=1$ the result is
$\Omega$, which succeeds for every $X$.

For $X=\{\Omega\}$ the local formula already gives a false positive.
Take $F=\Omega\hole_q$. The head computation never visits $q$,
but (3) gives $p(b)=0$ and $S_q=\{0\}$. Indeed neither $\og$ nor
a positive number of vacuous abstractions over $\Omega$ can reduce
to $\Omega$.

\begin{prop}[Identical subtrees]\label{prop:locality}
For some $X$, one relative activity tree has two identical subtrees
whose root questions are respectively a permanent argument test
with no visit and a visit of arity zero.
\end{prop}
\begin{proof}
Let $\Phi(A)=\{U:\SA_A(U)\}$ and take
$X=\bigcap\{A:\Phi(A)\subseteq A\}$. Monotonicity gives
$\Phi(X)\subseteq X$. Applying $\Phi$ once more shows that
$\Phi(X)$ belongs to the family being intersected, so
$X=\Phi(X)$. Since $\Phi(X)$ is closed under expansion, $B_X=X$.
By (3), for every $U$,
\[
              \AX(\Omega U)\ \Longleftrightarrow\
              U\in X\ \Longleftrightarrow\ \AX(U).
\]

Take source $\I$ and answer the first question by application.
Leave slot $2$ on the right unfilled. On the left consider the
following programs, writing $e$ for $\use$ and
$\Delta=\lambda x.xx$ in literal instructions.
\[
             \Delta\Delta
             \qquad\text{and}\qquad
             e(e(e(e\,e))).
\]
Each has nine constructors. All are requested before either branch
asks for slot $2$. With the initial application included, the
successive slot numbers in the two runs are
\[
\begin{array}{@{}l@{\qquad}l@{}}
 \Delta\Delta &0,1,3,5,7,4,11,13,8,14\\
 e(e(e(e\,e))) &0,1,3,4,7,8,11,12,15,16 .
\end{array}
\]
These sequences follow by weak head contraction, sharing a slot
when a variable is copied. In the first run, after the two abstraction
bodies expose their left variables, their right variables are read
at $8$ and $14$. In the second run each $e$ returns its argument.

Both stages have next fresh number $21$. For the same filling of
slot $2$, let $U$ be its reading with source $\I$. The first program
gives $\Omega U$, and the second reduces by head steps to $U$.
Their functions on completions agree. They are nonconstant since
$\Omega\in X$ and $\I\notin X$. Hence both ask for slot $2$.
The equal functions and equal next fresh numbers give identical
subtrees by Lemma~\ref{lem:local} and induction on addresses. Only
the second computation visits that slot.
\end{proof}

\section{One permanent argument and exact normal forms}\label{sec:targets}

We now keep just the frame responsible for (3). For a predicate $X$
write
\[
 M\preceq_X^{\,f}N
 \quad\Longleftrightarrow\quad
 \forall C\quad \AX(\Omega\, C[M])\ \Longrightarrow\ \AX(\Omega\, C[N]).
 \tag{9}\label{eq:framed}
\]
This restriction of the strong activity tests reads the predicate
$B_X$ in every context. In particular, for $X=\{t\}$ it reads
reducibility to $t$. If $t$ is normal this is equivalent to
$\beta$-convertibility to $t$, by Church--Rosser. Thus
\[
  \sqsubseteq_{m1}=\bigcap_{t\in\NF}\preceq_{\{t\}}^{\,f},
  \qquad
  \sqsubseteq_{[\I]_\beta}=\preceq_{\{\I\}}^{\,f}
\]
are the two preorders of~\cite[\S6.5]{Man}. In the first expression
each singleton is tested separately. Taking $X=\NF$ in (9) would
only ask for existence of a normal form.

For a set of targets $\Pow$ let $M\le_{\Pow}^{\,s}N$ mean that for
every simultaneous substitution $\sigma$, finite stack $\arglist$
and $t\in\Pow$,
\[
         (M\sigma)\arglist\red t
         \quad\Longrightarrow\quad (N\sigma)\arglist\red t .
 \tag{10}\label{eq:stack}
\]
Only the values of $\sigma$ on the free variables of $M,N$ matter.
Both substitutions and arguments may use arbitrary open terms.
We use de Bruijn indices for the targets. In particular
$\underline 0$ denotes the variable which would be bound by adding
one outer abstraction.

\begin{thm}[Exact stack tests]\label{th:stack}
Suppose $\Pow$ is a family of normal forms closed under taking
the body of an abstraction and both parts of an application, with
the body read in its own scope. Then
\[
              \bigcap_{t\in\Pow}\preceq_{\{t\}}^{\,f}
              \ =\ \le_{\Pow}^{\,s}.
\]
In particular,
\[
 \sqsubseteq_{m1}\ =\ \le_{\NF}^{\,s},
 \qquad
 \sqsubseteq_{[\I]_\beta}\ =\ \le_{\{\I,\underline 0\}}^{\,s}.
\]
In the identity statement the target $\underline 0$ is necessary.
\end{thm}

\subsection{A marked call}

A call of $M$ may receive arguments containing copies of the same
call. We give each call one extra head step so that we can replace
the calls in its arguments by induction on a shorter derivation.

We use finite derivations $U\Downarrow t$ with rules
\[
\frac{}{x\Downarrow x}\qquad
\frac{U\Downarrow u}{\lambda x.U\Downarrow\lambda x.u}\qquad
\frac{U\Downarrow u\quad V\Downarrow v\quad u\text{ neutral}}
     {UV\Downarrow uv}\qquad
\frac{U\wh V\quad V\Downarrow t}{U\Downarrow t}.
\]
A derivation gives $U\red t$. Conversely if $U\red t$ with $t$ normal,
factor the reduction into its weak head segment and internal part.
For a variable the internal part is trivial. For an abstraction use
induction on its body, and for an application use induction on both
parts. Prepend the head segment by the last rule. This proves
$U\Downarrow t$.

Fix $M,N$ and generate a relation $U\mathrel{\mathcal R}V$ by
reflexivity on variables, compatibility with application and abstraction,
and the rule
\[
       \frac{\sigma(x)\mathrel{\mathcal R}\tau(x)
                       \text{ for every }x}
            {\I(M\sigma)\mathrel{\mathcal R}N\tau}.
 \tag{11}\label{eq:mark}
\]
The extra application of $\I$ marks a call. The relation is reflexive
on all terms. It is closed under simultaneous substitution of related
terms. To verify this, first check closure under common renaming,
by induction on the rules. Then lift substitutions at a binder by
renaming their images and fixing the new index. At a mark, compose
the substitutions in its premise with the incoming ones. The outer
$\I$ is closed and stays in place.

\begin{lem}\label{lem:mark}
If $U\mathrel{\mathcal R}V$ and $U\wh U'$, then either
\begin{enumerate}
\item $V\wh V'$ for some $V'$ with $U'\mathrel{\mathcal R}V'$, or
\item for some $\tau$ and $\arglist$,
\[
        V=(N\tau)\arglist\qquad\text{and}\qquad
        U'\mathrel{\mathcal R}(M\tau)\arglist .
\]
\end{enumerate}
\end{lem}
\begin{proof}
Induct on the head step. At the root, ordinary compatibility gives
two matching redexes, with related contracta by substitution. If the
rule at the root is (11), then $U'=M\sigma$ is related to $M\tau$
by reflexivity and substitution. This gives the second case with
empty stack. A head step on the left of an application appends the
right-hand argument of $V$ to the stack in the second case, or lifts
the matching step in the first. A mark itself always contracts at
the root.
\end{proof}

\begin{lem}[Replacement]\label{lem:transfer}
Under the closure hypotheses of Theorem~\ref{th:stack}, assume
$M\le_{\Pow}^{\,s}N$. If $U\mathrel{\mathcal R}V$, $U\Downarrow t$
and $t\in\Pow$, then $V\red t$.
\end{lem}
\begin{proof}
Induct on the derivation of $U\Downarrow t$. At a variable the two
terms coincide. At an abstraction, apply induction to its body.
At an application with neutral output head, (11) cannot be the last
rule relating the inputs. Its function $\I$ could not reduce to a
neutral term. Thus compatibility supplies both premises and the
hypotheses on $\Pow$ allow induction at the two targets.

At a head step use Lemma~\ref{lem:mark}. In the first case induction
gives $V'\red t$. In the second it gives
$(M\tau)\arglist\red t$. These are already the substitution and the
arguments from the right-hand computation. Apply (10) once to obtain
$(N\tau)\arglist\red t$, as required.
\end{proof}

\subsection{Closing and opening a test}

\begin{proof}[Proof of Theorem~\ref{th:stack}]
For a normal target $t$, reducibility to $t$ is invariant under
weak head steps by confluence. By Lemma~\ref{lem:capture} we may
therefore use indexed one-hole programs throughout this proof.

Suppose first that (10) holds and $C[M]\red t\in\Pow$.
Then $C[\I M]\red C[M]\red t$, so $C[\I M]\Downarrow t$.
The two terms $C[\I M]$ and $C[N]$ are related by $\mathcal R$.
In the hole use (11) with the same renaming on both sides to account
for capture. Apply Lemma~\ref{lem:transfer} and (3).

Conversely, choose $n$ larger than all free indices of $M,N$ and
abstract the hole over names $n-1,\ldots,0$ in that order, outermost
first. Supply
$\sigma(n-1),\ldots,\sigma(0)$ followed by $\arglist$. Denote the
resulting one-hole context by $E$. For either $U=M,N$,
\[
                            E[U]\red (U\sigma)\arglist .
\]
Indeed, the innermost binder catches name $0$, the next name $1$,
and so on. Successive contractions perform the simultaneous
substitution, shifting each actual argument past the remaining
binders. Preservation of the target in $E$ gives $E[N]\red t$,
so confluence with the displayed reduction gives $(N\sigma)\arglist
\red t$. This proves the general assertion, including the first
specialization.

For the identity, $\{\I,\underline 0\}$ is closed under the required
operations, so its stack tests suffice. In the reverse direction the
only additional target to check is $\underline 0$. Put one more
abstraction around the entire test $E$, binding that index. The
inner binders already account for every free name of $M,N$.
Consequently the body of this abstraction reduces to the same
$(U\sigma)\arglist$ in the extended scope. Reduction to $\I$ under
the new test is precisely reduction to $\underline 0$ in the body.

To see necessity, take $M=x$ and $N=\lambda y.xy$ for $y$ fresh.
On a nonempty stack the extra abstraction contracts away. With an
empty stack, if $\sigma(x)\red\I$, then also
$\lambda y.\sigma(x)y\red\I$, choosing the binder fresh.
Thus (10) holds with just target $\I$. Yet $\lambda x.M$ is $\I$
and $\lambda x.N$ is the distinct normal form $\lambda x y.xy$.
\end{proof}

In particular, equality of the two relative activity trees for
$X=\{\I\}$ forces equality on the two-target stack tests. Indeed,
restrict the programs compared by the trees to the frame (9) and
apply Theorem~\ref{th:stack} in both directions. This gives a way to
read exact answers from an argument that is never called by the
outer head computation.

\clearpage
\section{Formal verification}\label{sec:lean}

The Lean~4 development uses the standard library. Its basic terms
are finite de Bruijn expressions with unrestricted free indices.
The reflexive transitive closures of parallel reduction and ordinary
one-redex reduction are proved equal. A one-hole context and a program have
separate inductive definitions. The left side of
Theorem~\ref{th:main} quantifies over ordinary named one-hole contexts.
The map \texttt{Context.named} applies each name binding to both the
hole and the fixed subterms.

The tree type is a function from lists of answers to optional labels.
Two definitions are used. The first, \texttt{readTree}, locates a
visit with the two probes. The second, \texttt{tree}, uses $L$ at
every node. The proof of \texttt{read\_correct} identifies them by
induction on a finite address. In \texttt{recover} the measure for
the converse is the sum of the sizes of the programs at the remaining
slots.

For Section~\ref{sec:infty}, Lean uses the greatest relation given
by the three unfolding rules and the finite-predecessor description
of root activity on reachable trees. It proves the reduction to a
parameter on finite terms, the finite-target specialization and tree equality
for this coinductive presentation. The equivalence with transfinite
strong convergence and the root-activity facts justifying these
definitions are the cited results of Czajka~\cite{Cza}.

The following declarations are in the namespace \texttt{Interaction}.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean declaration\\
\midrule
Reduction and factorization & \texttt{reduction}, \texttt{Red.join}, \texttt{Red.factor}\\
Lemma~\ref{lem:floor}, Proposition~\ref{prop:floor} & \texttt{Floor.unique}, \texttt{floor\_iff}, \texttt{sa\_head}\\
Proposition~\ref{prop:infty} & \texttt{Infinitary.bridge}, \texttt{Infinitary.representation}\\
Lemmas~\ref{lem:capture} and~\ref{lem:many} & \texttt{realize}, \texttt{named\_equiv}, \texttt{many\_iff}\\
Proposition~\ref{prop:passive} & \texttt{first\_visit}, \texttt{Form.passive}\\
Theorem~\ref{th:probes}, Lemma~\ref{lem:local} & \texttt{scout\_weak}, \texttt{scout\_head}, \texttt{scan\_correct}\\
Theorem~\ref{th:main} & \texttt{read\_correct}, \texttt{recover}, \texttt{main}\\
Corollaries~\ref{cor:frame} and~\ref{cor:beta} & \texttt{channel}, \texttt{saturation}, \texttt{response\_beta}\\
Example~\ref{ex:four} & \texttt{same\_four}, \texttt{different\_fifth}\\
Theorem~\ref{th:three} & \texttt{three\_tests}, \texttt{response\_depth}\\
Lemma~\ref{lem:dark}, Theorem~\ref{th:arity} & \texttt{Form.normal}, \texttt{passive\_forces}, \texttt{arity}\\
Proposition~\ref{prop:locality} & \texttt{Locality.fixed}, \texttt{Locality.equal\_subtrees}\\
Lemmas~\ref{lem:mark} and~\ref{lem:transfer} & \texttt{Link.step}, \texttt{transfer}\\
Theorem~\ref{th:stack} & \texttt{named\_stack}, \texttt{named\_identity}, \texttt{eta\_test}\\
\bottomrule
\end{tabular}
\end{center}
The audit checks the declarations and prints their axiom dependencies.
The exported proofs and their dependencies were replayed in the Lean
kernel and checked with Nanoda, allowing propositional extensionality,
classical choice and quotient soundness.

\end{document}